\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Clause exchange between polynomial calculus and sums of squares}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Clause Exchange between Polynomial Calculus and Sums of Squares},
  pdfkeywords={proof complexity, polynomial calculus, sums of squares, pigeonhole principle, clause exchange}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\SOS}{\mathsf{SOS}}
\newcommand{\PCR}{\mathsf{PCR}}

\newcommand{\MC}{\mathcal M}
\newcommand{\PP}{\mathcal P}
\newcommand{\AC}{\mathcal A}
\newcommand{\E}{\mathcal E}
\newcommand{\lawc}{\mathsf{Case}}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\B}{\{0,1\}}
\begin{document}
\title{Clause Exchange between Polynomial Calculus\\[2pt] and Sums of Squares}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
A calculation modulo a prime can force every pigeon to participate
in a matching. A real sum-of-squares proof can then show that there
are too few holes. We construct linear-size formulas of bounded
width and occurrence for which one batch of binary clauses joins
these calculations at polynomial cost. Choosing a method at each
leaf of a decision tree costs exponentially much, even if that
method can reuse its own clauses. Every polynomial-cost hybrid
proof has a path with linearly many distinct clauses used across
methods, each with a different representative input bit.
For a fixed list of prime fields together with real sums of squares,
we realize every nontrivial monotone law of polynomial feasibility
under certified clause exchange. We can simultaneously prescribe
the case law subject to monotonicity, inclusion and agreement on
singletons. The lower bounds use a common test for excluded tuples
and a positive moment functional on local affine solution sets.
\end{abstract}

\section{When must two methods communicate?}\label{sec:intro}

Suppose a formula contains two contradictions guarded by opposite
values of a bit. One method can handle the first contradiction
and another can handle the second. Both may be indispensable, yet
one query lets us choose between them. No intermediate conclusion
has to pass from one method to the other.

Now let each of $2n$ pigeons name one of $n$ holes, with a separate
option to drop out of the matching. A sparse system of equations modulo $p$ rules out
every opt-out. A real proof can then count occupied holes. In our
encoding, proving that each pigeon must participate is cheap. Querying
the bits until one method can finish is expensive. Here is the
two-method result. Section~\ref{sec:rules} gives the precise costs.

\begin{theorem}[Modular proofs and real positivity]\label{thm:two}
For each prime $p$ there are unsatisfiable CNFs of length $\Theta(n)$,
bounded width and bounded variable occurrence with the following
properties. Ordinary resolution is always available.
\begin{enumerate}
\item Polynomial calculus with resolution over $\F_p$ can certify
$4n$ binary clauses directly from the input. Together with the input
these give a real sum-of-squares refutation. The total cost is polynomial.
\item If either method is absent, even arbitrary clause exchange
and branching cost $2^{\Omega(n)}$. This remains true with any fixed
finite list of other prime fields.
\item Even with both methods, case analysis with a method chosen at
each leaf costs $2^{\Omega(n)}$, even with local reuse. Every
polynomial-cost hybrid proof has a path with $\Omega(n)$ distinct
clauses used across methods, matchable to distinct bits they contain.
\end{enumerate}
\end{theorem}

\subsection{A simultaneous realization theorem}
Fix a finite set $\PP$ of primes. Method $p$ means polynomial
calculus with resolution ($\PCR$) over $\F_p$, and $\star$ denotes
real sums of squares ($\SOS$). Put $\MC=\PP\cup\{\star\}$.
For a subset $A\subseteq\MC$ we allow precisely those methods,
in addition to resolution. In an \emph{exchange} proof each message
is a clause certified by one method from the input and previous
messages. A \emph{hybrid} can also branch. A \emph{case} proof
branches without messages and uses one certificate per leaf.
A \emph{native} proof consists of a single refutation. We also allow
\emph{local reuse} as a variant of case analysis. Each leaf may privately
reuse clauses proved there by resolution and one chosen method.

A clause is used \emph{across methods} when its producer and a
certificate citing it have different method labels. Each resolution
certificate can be assigned to either side in the two-method example,
or to any available method in general. The path bounds hold for
every such assignment. The path may depend on the assignment.

A law assigns value one to those $A$ for which a family has
polynomial-cost proofs of the specified kind. Here polynomial means polynomial in input length,
with a single polynomial bound for the family. For a monotone
$f:2^\MC\to\B$ let $i_f(A)=\max_{a\in A}f(\{a\})$, with empty
maximum zero. Thus $i_f$ records whether some available method succeeds alone.

\begin{theorem}[Joint realization]\label{thm:joint}
Let $f,g:2^\MC\to\B$ be monotone and satisfy
\begin{equation}\label{eq:laws}
 f(\varnothing)=0,\qquad f(\MC)=1,\qquad i_f\le g\le f .
\end{equation}
One family of unsatisfiable CNFs with $\Theta(n)$ bits and literal
occurrences, bounded width and bounded occurrences per bit realizes
the following laws simultaneously for all $A$. Both case conventions give the same entry on this family.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Rule & Native & Case & Exchange & Hybrid\\
\midrule
Polynomial feasibility & $i_f(A)$ & $g(A)$ & $f(A)$ & $f(A)$\\
\bottomrule
\end{tabular}
\end{center}
Every zero entry has cost $2^{\Omega(n)}$. Positive case entries
have constant query depth. Positive exchange entries require at
most one simultaneous batch of bounded-width clauses with $O(n)$
literal occurrences, followed by a terminal certificate.

There are constants $a,c>0$ such that if $g(A)=0$, then for every
hybrid proof of cost below $2^{cn}$ and every labeling, some path
contains at least $an$ distinct clauses used across methods that
can be matched to distinct input bits they contain.
In particular, if $g(A)=0<f(A)$, every polynomial-cost proof family
uses $\Omega(n)$ distinct bits and $\Omega(n)$ literal occurrences
in such clauses on one path for all sufficiently large $n$.
One polynomial-cost family uses $O(n)$ of each in total.
\end{theorem}

All constants may depend on the laws and method list. The construction
is existential. In particular no uniform algorithm for finding the
formulas is required. Taking $g=i_f$ gives a family where every
successful set without a successful singleton must communicate to achieve polynomial cost.

\begin{example}\label{ex:three}
For $\MC=\{2,3,\star\}$ let $f$ require either $2$ and $\star$,
or $3$ and $\star$. Let $g$ require all three. Either pair containing
$\star$ succeeds in one batch and requires linear communication
at polynomial cost. With all three methods, a constant-depth case
tree suffices. The pair $\{2,3\}$ still incurs exponential cost with arbitrary exchange and branching.
\end{example}

\subsection{What changes when a real method is added?}
The finite-field exchange model and its width and composition
properties were studied in \cite{LiWidth,LiComposition}. For prime
fields alone the joint law and the pathwise message bound are
known \cite{LiBases}. The order of such exchanges is studied
in \cite{LiOrder}. Here we extend the realization to a real method
that can use a clause both as an equation and as an inequality.
We also sharpen what is counted. The earlier path bound counts
all messages. Section~\ref{sec:counting} counts only cited clauses
that pass between different labels. The proof must therefore tolerate
arbitrary reuse within a method at a leaf.

Classical separation results distinguish polynomial calculus in
different characteristics \cite{BGIP}. For the twin-variable encoding see \cite{ABRW}. Real positivity lower bounds for parity
and related constraint systems appear in \cite{Grig,Schoenebeck}.
Bonacina, Galesi and Lauria~\cite{BGL} use roots of unity
and Fourier encodings in lower bounds for both algebraic systems.
Our characters produce two tests on the same local tuples, so a
clause certified by one method remains valid for the other.
Atserias and Hakoniemi~\cite{AH} relate size to degree for static
real proofs. We use the graph functional pigeonhole degree theorem
of Mik\v{s}a and Nordstr\"om~\cite[Theorem~5.8]{MN}. The use of
theory lemmas in propositional reasoning is also central in
$\mathrm{Res}(T)$~\cite{RKG}. Our model charges the certificates
and restricts communication to clauses on input bits.

\paragraph{Proof strategy.}
Two difficulties arise in applying individual lower bounds. A
wide clause proved over a finite field supplies an inequality
for the next real identity. Conversely, a short real identity
could certify a clause unavailable to the finite fields. We use
a common test for Boolean exclusions. In the affine case its real
form is positive on squares. On the pigeonhole side we identify
the same surviving partial matchings in every field. Products
of these tests handle disjoint inputs even when a message mentions
several components.

The construction has a second feature. Both the main constraints
and the equations enforcing their activation use two shares per
symbol. The shares hide a decision from a single query and allow
one random restriction to control every written monomial. These
uses of the same encoding are logically separate.
Sections~\ref{sec:transfer}--\ref{sec:matching} establish the
lower-bound tests. For the construction itself one can start
at Section~\ref{sec:blocks} and use Corollary~\ref{cor:residual}
as the only lower-bound input there and in Section~\ref{sec:case}.

\section{Rules, costs and simulations}\label{sec:rules}

\subsection{Three kinds of certificate}
For each bit $x$ use formal symbols $x,\bar x$. For a literal $\ell$
let $z_\ell$ be the symbol of the opposite literal. Write
\[
 P_C=\prod_{\ell\in C}z_\ell,\qquad L_\ell=1-z_\ell,\qquad
 I_C=\sum_{\ell\in C}L_\ell-1 .
\]
Thus $P_C$ indicates falsity and $P_\varnothing=1$. Clauses have
no repetitions or complementary pairs. To certify $C$, add the
units making every literal of $C$ false and refute. For inputs, messages and units we always use these
same masks. A unit asserting a symbol $u$ supplies $\bar u=0$, where $\bar{\bar x}=x$.
The empty clause is the terminal target.

\begin{itemize}[leftmargin=1.5em]
\item \textbf{Resolution} uses resolution and weakening.
\item \textbf{PCR} uses equations $P_D=0$ of available clauses
and temporary units, $u^2-u=0$ for both symbols of each bit, and
$x+\bar x-1=0$. Lines are formal polynomials asserted to be zero.
A rule takes a linear combination of two previous lines or
multiplies one line by a symbol. A refutation ends with $1$.
Degree is the largest formal degree on a line.
\item \textbf{Real sums of squares} uses an identity
\begin{equation}\label{eq:sos}
 -1=\sum_i q_i^2+\sum_E h_E E+\sum_{D,j}q_{D,j}^2 I_D .
\end{equation}
Here $E$ ranges over the same axiom polynomials as in PCR, and $D$
ranges over available clauses and temporary units. The identity
holds in the formal real polynomial ring. There are no products of
different inequality premises.
\end{itemize}

All certificates use only input bits. In particular a formula used
to describe their values introduces no proof variables. The cost
includes the input, queries, clauses, premise uses, lines, terms,
coefficients and occurrences of symbols in all monomials. PCR lines
are expanded with like terms collected. In \eqref{eq:sos} each $h_E$
and each polynomial being squared is expanded. Squares themselves
need not be expanded. Real coefficients have unit cost. Our upper
bounds also use only rationals of polynomial bit length. Charging
binary indices changes costs by at most a polynomial.

A flat proof is a sequence of certified messages followed by a
terminal certificate. In a simultaneous batch no message uses another
message in the batch. At each node of a hybrid tree a list of
messages may precede a query or a terminal certificate. Queries
give their two children opposite units. Only path units, input
clauses and earlier messages at the node or its ancestors are available.
Both children must be present and every leaf must refute.
A path assigns each queried bit once. Repeated queries can be
bypassed by following their fixed answers. Each node
is paid for at each occurrence. A pure case tree has no messages.
Every message counts, including a resolution conclusion passed to
another certificate. Internal lines of a single certificate are private.
Write $\lawc$ for the minimum pure case cost on the input and
method list under discussion.

\subsection{Restrictions and guards}
\begin{lemma}\label{lem:simulation}
Fixing input bits to constants preserves each proof type with
polynomial overhead. A hybrid of cost $S$ yields a flat refutation of cost
$(2+S)^{O(1)}$. In lower bounds one may simulate resolution by PCR
over any chosen prime field with polynomial overhead.
\end{lemma}
\begin{proof}
For resolution delete satisfied clauses and false literals.
A restricted inference survives or reduces to weakening. For PCR
substitute complementary constants and omit trivial lines.
For a proof on a restricted input also fix, arbitrarily, any bits
no longer occurring in that input. For an intermediate calculation
to be lifted back to the original input keep its original bit set.
A true message disappears. A message made false becomes a terminal
certificate, so later steps there can be pruned. Suppress queries
with fixed answers.

For a real identity the only extra issue is a satisfied clause $D$.
Its equation vanishes and its inequality polynomial becomes
$c+\sum L_\ell$ with $c$ a nonnegative integer and the sum over
unfixed literals. Replace $cq^2$ by $c$ copies of $q^2$ and write
\[
 q^2 L_\ell=(qL_\ell)^2+q^2(L_\ell-L_\ell^2).
\]
The correction is a multiple of a Boolean equation. Expanding it
takes at most a quadratic number of monomial products per square.
This argument applies to satisfied messages as well as inputs.

To flatten a tree, process nodes from the root down, resolving
child exclusions on return. At a path $\rho$ first restrict the
local certificates by its units. Skip true conclusions and stop
at a false one. For each remaining target $C$ in restricted form
send $\neg\rho\lor C$, where $\neg\rho$ is the disjunction negating
the path. Falsifying the new target supplies the path units. A
surviving restricted premise $D$ comes from a clause $D'$ with
additional false literals, possibly from an ancestor guard. If
their falsity symbols are $z_1,\ldots,z_a$, use
\begin{align*}
 P_D &= P_{D'}+\sum_{i=1}^a P_D\Big(\prod_{j<i}z_j\Big)(1-z_i),\\
 I_D &= I_{D'}-\sum_{i=1}^a(1-z_i).
\end{align*}
Each $1-z_i$ follows from a path unit and complementation.
For a unit asserting $z_i$, subtract $z_i+\bar z_i-1$ from $\bar z_i$.
These identities lift the equation and inequality premises of
\eqref{eq:sos}, expanding squares only in equation corrections.
PCR uses successive symbol multiplications for the first identity.
Resolution removes the extra literals by resolving with units.
A terminal target gives the path exclusion. Sibling exclusions
imply the parent exclusion by resolution. Each earlier message
is referenced as a premise, so its certificate is never recopied
recursively. All local overheads are polynomial in $2+S$.

Finally, for a resolution step with resolvent mask $U$,
complete the parent masks by missing factors to get $Ux$ and
$U\bar x$. Subtract $U(x+\bar x-1)$ from their sum. Weakening
is multiplication, and the same calculation works under units.
\end{proof}

\subsection{Counting only clauses used by another method}\label{sec:counting}

A proof might pass many clauses from one certificate to the next
without ever switching methods. We count a clause only when a
certificate with a different label actually cites it. A PCR or
$\SOS$ certificate carries its method as label. Assign each
resolution certificate any label in $A$, independently of the others.
If $A=\varnothing$, use a single resolution label. Each premise use
specifies its source, even if several occurrences could supply it.
A clause counts whether used as an equation or as an inequality.
Input clauses and path units are always free of a method label.

For a path $P$ in the original tree let $\mathcal X_P$ be the set
of distinct message clauses cited on $P$ by a certificate whose label
differs from that of the supplying certificate. Count a clause at
its use, so a use confined to one branch makes no contribution on
a sibling branch. Put
\[
  v_P=|\operatorname{vars}(\mathcal X_P)|,\qquad
  \nu_P=\text{maximum matching size between $\mathcal X_P$ and its bits}.
\]
An edge means that the bit occurs in the clause, with either sign.
A flat proof has just one path.

For example, suppose that a modular certificate supplies $C$,
a second certificate over the same field uses $C$ to supply $D$,
and a real certificate uses only $D$ from this pair. Then $D$
counts and $C$ does not. If the real certificate is used only
after a query with answer zero, the other branch need not count
either clause.

Write $\lawc_{\mathrm{loc}}$ for the minimum cost of a case tree
in which each leaf may use a flat proof with resolution and at most
one method from $A$, chosen at that leaf. Its internal messages
are paid for and stay at that leaf. The following variant of the
path simulation in \cite{LiBases} allows this local reuse in return
for counting only uses across methods.

\begin{proposition}[Simulation by delayed queries]\label{prop:path}
For every labeling of a hybrid proof of cost $S$,
\begin{equation}\label{eq:scan}
 \lawc_{\mathrm{loc}}\ \le\
 (2+S)^C \max_P\sum_{j=0}^{\nu_P}\binom{v_P}{j}
\end{equation}
for a fixed $C$. On $O(n)$ bits an exponential lower bound on
$\lawc_{\mathrm{loc}}$ thus gives the path conclusion of
Theorem~\ref{thm:joint}.
\end{proposition}
\begin{proof}
\hl{Scan at the point of use}
Traverse the old tree, retaining all answers. At an old query
follow the known answer if there is one, branching otherwise.
Visit the certificates in order, including the terminal certificate.
Before each visit, scan all cited messages of a different label
in a fixed order. Do this even if the target is already true.
Skip each premise already made true. For every other premise,
query its free literals in a fixed order until one is true.
Continue separately on each success. If all literals are false,
designate the earlier occurrence that supplied this now-false
clause and stop. If all scans through an old terminal succeed,
designate that terminal instead.

\hl{Reconstruct a leaf proof}
In either event the designated target is false under the answers
$\rho$ so far. Truncate the history at the designated certificate
and retain only certificates with its label, in their original order. Every premise
of a different label used by this subsequence has already been
scanned successfully or was true when skipped. In the failure
case this holds because the supplier was visited strictly before
the failed use. All such premises remain true under $\rho$.

Restrict the subsequence by $\rho$ as in Lemma~\ref{lem:simulation}.
All original path units in this subsequence hold under $\rho$.
For a target not made true, the temporary units either hold or
are exactly the units falsifying its restricted form.
True conclusions disappear. Keep each surviving clause in its
restricted form, and stop at the first false conclusion, which
becomes a refutation. An earlier premise of the same label either
disappears or is available in exactly the required form. Lift
restricted input premises using the new path units, as in the
guard calculation of Lemma~\ref{lem:simulation}. This gives a legal
flat proof at the leaf using at most one method besides resolution.
Its cost is polynomial in $2+S$ because each certificate in the
subsequence is processed at most once.

\hl{Count the copies}
Fix an old step, including a position in its list of premise uses.
Its ancestry fixes all old query outcomes. Record the set of
fresh bits at which earlier scans first succeeded. This set
determines the history reaching the step. Replay the queries in
order, making a fresh scanned literal true exactly when its bit is
in the record. A failed literal query fixes that bit, so it cannot
be recorded later. Each success permanently satisfies its clause.
Thus the recorded bits match distinct members of $\mathcal X_P$
on any original path $P$ extending the step. The binomial sum in
\eqref{eq:scan} bounds the number of histories. Each copy contributes
at most polynomially many scan nodes and a polynomial cost for its
possible failure leaf. There are polynomially many old positions.

Finally, if $\lawc_{\mathrm{loc}}\ge2^{\beta n}$ and $v_P\le Kn$,
bound the sum by $t^{-\nu_P}(1+t)^{Kn}$ for $0<t<1$.
Choose $t$ with $K\log_2(1+t)<\beta/3$ and then $c>0$ with
$Cc<\beta/3$. For $S<2^{cn}$ some $\nu_P$ must be linear in $n$.
\end{proof}

For comparison, scanning every message when it is issued makes
all earlier messages true at each failure. The same argument then
bounds $\lawc$ using all distinct messages on $P$, as in
\cite{LiBases}. Delaying a scan until use is what lets us ignore
purely internal reuse.

\section{A common test for certified clauses}\label{sec:transfer}
We first isolate the lower-bound argument. It will apply to a
disjoint collection of systems. Some systems have affine equations,
others have matching constraints. In the presence of $\SOS$ we
will need only affine systems.

\subsection{Local functions}
Let $\Omega=\prod_{i\in E}D_i$ be a finite product with
$2\le |D_i|\le D$ for a constant $D$. A function \emph{on} $U$
depends only on coordinates in $U$. Over a field $K$ let $R_{K,j}$
be the span of functions on sets of at most $j$ coordinates.
The constant and the indicators of all but one value form a
one-coordinate basis. Their tensor products of support size at most
$j$ form a basis of $R_{K,j}$. In particular
$R_{K,i}R_{K,j}\subseteq R_{K,i+j}$. An element of $R_{K,j}$ may
involve all coordinates in its sum.

A system consists of constraints of bounded arity on $\Omega$.
Each symbol is encoded by one bit per value, an at-least-one clause
and pairwise at-most-one clauses. A forbidden tuple is excluded by
the disjunction of the negated bits of its values. This is the
\emph{direct encoding}. We also use the following encoding of
exactly the same constraints.

\begin{definition}[Two shares]\label{def:shares}
Identify each $D_i$ with a cyclic group of the same order. Use two
separate one-hot symbols $y_i^+,y_i^-$. Read the value of coordinate
$i$ as $y_i^++y_i^-$ or $y_i^+-y_i^-$, as specified for that
coordinate. Encode each constraint by its full forbidden table on
the shares in its scope. The decoded value has no variable.
\end{definition}

For a positive integer $b$ put $r=4b$, taking $b$ at least
the maximum constraint arity. We list the properties required of
a local test.
\begin{enumerate}
\item For $|U|\le r$ there are nonempty tables $\AC(U)$ of tuples
satisfying all constraints scoped in $U$. For each field $K$ being
used there is a linear map $\Phi_K$ from $R_{K,r}$ to a $K$-vector space with
$\Phi_K(1)\ne0$. For a function $f$ on $U$,
\begin{equation}\label{eq:test}
 \Phi_K(f)=0\quad\Longleftrightarrow\quad f|_{\AC(U)}=0 .
\end{equation}
The tables are common to the fields. For $j<r$, if
$f\in R_{K,j}\cap\ker\Phi_K$ and $z$ is a one-coordinate function,
then $\Phi_K(zf)=0$.
\item When $\SOS$ is used, there is a real linear functional
$\E$ on $R_{\R,2r}$ which averages functions on each set of at most
$r$ coordinates uniformly over its table and satisfies
\begin{equation}\label{eq:positive}
                     \E(f^2)\ge0\qquad(f\in R_{\R,r}).
\end{equation}
\end{enumerate}
We call these the local test conditions. They do not presuppose
a probability distribution on global solutions.

\begin{lemma}[Passage from local tests to cost]\label{lem:transfer}
Suppose the conditions hold for $b=\Omega(n)$ on a family of
bounded-arity systems with $O(n)$ coordinates. For the encoding
of Definition~\ref{def:shares} every flat or hybrid proof using
the indicated methods costs $2^{\Omega(n)}$. Include a field
for simulating resolution.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:simulation} it suffices to rule out small flat
proofs after resolution has been simulated. Fix such a proof of
cost $S$. List the following products, with repetitions allowed.
\begin{itemize}[leftmargin=1.45em]
\item All monomials of PCR lines, of equation multipliers and of
polynomials being squared.
\item The mask of each message and every prefix of that mask,
in a fixed literal order. Include the final target.
\end{itemize}
There are $O(1+S)$ products. Input masks and their prefixes already
involve at most $b$ coordinates.

\hl{One substitution for the proof}
Independently at each coordinate, choose a share by a fair coin
and fix it to a uniform value. Express the other share as the
unique function of the underlying coordinate giving the specified
sum or difference. Evaluate its bits as indicators and their twins
as complementary indicators. Each symbol on a chosen coordinate
has probability at least $1/(2D)$ to be fixed to zero, including
a twin. For a product touching $h$ coordinates choose one factor
from each. Independence across coordinates bounds survival by
$(1-1/(2D))^h$. Hence if $S<2^{cn}$ with $c$ small enough, a
union bound gives one substitution under which each listed product
is identically zero or is on at most $b$ coordinates. Use the same
substitution in all fields and over the reals. Input clauses are
valid on the tables of their scopes.

\hl{Transfer through PCR}
We now work with the evaluated functions. Inductively, each earlier
message mask vanishes on its table. A mask that is identically zero
can be assigned the empty support. Write $g$ for the mask of the
current target. For each certificate line $f$ we prove
\[
                       \Phi_K(gf)=0 .
\]
An input or earlier clause mask vanishes by \eqref{eq:test}, and
multiplication by $g$ preserves this by expanding $g$ into products
of one-coordinate indicators on at most $b$ coordinates. Boolean
and twin equations hold identically. The target's opposite units
vanish wherever $g=1$. Linear combinations preserve the conclusion.
Since $gf\in R_{K,2b}$, a multiplication step uses at most level
$2b+1$. The resulting line, being written, again has its guarded
image in $R_{K,2b}$. This argument allows cancellations in lines
without treating a whole line as local. The last line gives
$\Phi_K(g)=0$, which is the required pointwise assertion.

\hl{Transfer through real identities}
Multiply \eqref{eq:sos} by $g$ and apply $\E$. Terms from equations
have average zero. For each multiplier monomial the guard, the
monomial and the equation involve at most $3b$ coordinates.
The averaging condition implies that the uniform measure on a
larger table projects to the uniform measure on a smaller table
within radius $r$, by evaluating tuple indicators. In particular,
a previous mask vanishes on the enlarged table. A temporary unit
is annihilated by $g$. Pure squares have nonnegative contribution
since $gq^2=(gq)^2$ and $gq\in R_{\R,2b}$.

Let $D'=(\ell_1,\ldots,\ell_m)$ be any available clause, even a
wide one. Set $Z_0=1$ and $Z_j=\prod_{i\le j}z_{\ell_i}$. Then
\begin{equation}\label{eq:prefix}
 I_{D'}=-P_{D'}+\sum_{j=1}^m L_{\ell_j}(1-Z_{j-1}).
\end{equation}
Indeed, $\sum_j L_{\ell_j} Z_{j-1}=1-P_{D'}$.
In $\E(gq^2P_{D'})$ expand $q^2$ into pairs of monomials. Each
term uses at most $4b$ coordinates and has zero average by local
validity or the target units. Each remaining summand $H$ in
\eqref{eq:prefix} is Boolean on at most $b+1$ coordinates, by the
prefix bound. Hence
\[
                 \E(gq^2 H)=\E((gqH)^2)\ge0,
       \qquad gqH\in R_{\R,3b+1}.
\]
All these equalities are identities of functions in the domain
of $\E$. We get $-\E(g)\ge0$, so the Boolean function $g$ vanishes
at every tuple of its table. This proves the induction for either
method. The empty clause has mask $1$, a contradiction.
\end{proof}

\begin{lemma}[Independent components]\label{lem:tensor}
For the field part of the test, systems on disjoint coordinates
with a common $b$ may be conjoined. The tables are products.
\end{lemma}
\begin{proof}
Take the tensor product of the maps and restrict it to $R_{K,r}$
on the joint coordinates. By \eqref{eq:test}, on each local
function space the map factors through restriction to the table
followed by an injection. Tensoring these injections gives
\eqref{eq:test} on a joint scope. To check multiplication, restrict
first to the tensor product of the component spaces $R_{K,j}$,
which contains the joint $R_{K,j}$. The kernel there is spanned by
pure tensors with a factor in the corresponding restricted kernel.
This follows by extending a basis of each kernel to a full basis.
Multiplication by one coordinate affects one factor. A kernel
factor either stays unchanged or remains in the kernel at level
$j+1$. This proves the claim.
\end{proof}

\section{Sparse equations and positive local moments}\label{sec:affine}

\subsection{One incidence graph for both methods}
For a bipartite graph with rows on the left and columns on the right,
let $\partial U$ denote the columns adjacent to exactly one row in $U$.
We use a slightly stronger boundary estimate than the one needed
for the modular construction in \cite{LiBases}.

\begin{lemma}\label{lem:matrix}
There is a constant $\gamma>0$ such that for every sufficiently
large $n$ there is a simple bipartite graph $H_n$ with $2n$ rows,
$n$ columns, left degrees at most eight and right degrees at most
sixteen, such that for $R=\lfloor\gamma n\rfloor$,
\begin{equation}\label{eq:boundary}
             |\partial U|\ge2|U|\qquad (1\le |U|\le R).
\end{equation}
For each prime $p$ one can mark $n$ rows of the $2n$ by $n$
incidence matrix $M$ so that their unit vectors are independent
modulo $\im M$ over $\F_p$. The marks may depend on $p$.
\end{lemma}
\begin{proof}
Match the rows by independent uniform bijections to $2n$ slots,
two per column, eight times. Retain one copy of each adjacency.
For $5k\le n$ the probability that some $k$ rows have at most
$5k$ neighbors is at most
\[
  \binom{2n}k\binom n{5k}(5k/n)^{8k}
       \le \big[C(k/n)^2\big]^k .
\]
Within one bijection this uses sampling without replacement.
Choose $5\gamma<1$ and $C\gamma^2<1/4$. The sum for $1\le k\le R$
is below one. More than $5k$ neighbors with at most $8k$ incidences
give at least $2k$ unique neighbors. The cokernel has dimension
at least $n$ and is spanned by the images of the unit vectors.
\end{proof}

For marked right sides $b'$ (zero off the marks), there is for
each mark $i$ a row functional $\lambda_i$ with
\begin{equation}\label{eq:extract}
 \lambda_i^T M=0,\qquad \lambda_i^T b'=b'_i .
\end{equation}
Extend the corresponding coordinate functional on the marked
images to the whole cokernel. In particular, any nonzero marked
right side is inconsistent.

\subsection{Deleting and fixing columns}
Write $M_J$ for the matrix after deleting columns $J$ and put
$j=|J|$. A family of nonempty affine spaces $\AC(U)$ on coordinate
sets of size at most $v$ is \emph{projective} if every restriction
from a larger set onto a smaller one maps its space onto the
smaller space. Call $v$ the radius.

\begin{lemma}\label{lem:delete}
For $j\le R/16$ there is a set $D(J)$ of at most $j$ rows such
that, whenever $b'$ is zero there, the system
$M_J z=b'$ admits projective affine tables of radius
$\lfloor R/32\rfloor$ satisfying every row whose remaining scope
is in the table. This holds whether or not the system is consistent.
\end{lemma}
\begin{proof}
Let $D(J)$ be the union of all row sets $U$ of size at most $R$
with $\partial U\subseteq J$. Each has size at most $j$ by
\eqref{eq:boundary}. A unique neighbor of a union is a unique
neighbor of some member. Thus if a partial union has size at most
$j$, adjoining another such set gives size at most $2j\le R$,
so the new union still has size at most $j$. In particular
$D(\varnothing)=\varnothing$.

For a row vector $h$ of weight at most $R$,
\begin{equation}\label{eq:weight}
       \wt(M_J^T h)\ge |\partial(\supp h)\setminus J|
                              \ge \wt(h)-j .
\end{equation}
If $M_J^T h=0$, its support lies in $D(J)$ and $h^Tb'=0$.
For a coordinate set $U$ in the stated radius collect all equations
\[
  (M_J^T h)\cdot z=h^T b',\qquad
  \supp(M_J^T h)\subseteq U,\qquad \wt(h)\le\lfloor R/2\rfloor .
\]
Every witness in this list has weight at most $|U|+j$. Adding
two witnesses therefore stays within $\lfloor R/2\rfloor$,
and two representations of a left side give the same right side
by the kernel observation. The left sides form a subspace and the
right sides a linear functional on it. Extending this functional
gives a solution. Take all solutions as $\AC(U)$. Single-row
witnesses give local validity. For $U\subseteq V$ the equations
in the list for $V$ involving only $U$ are exactly the list for
$U$. Since the larger list is linearly closed, elimination proves
projectivity.
\end{proof}

\begin{remark*}
If $a\in\AC(J)$ is fixed, the tables on disjoint $U$ obtained by
taking the fiber at $a$ in $\AC(U\cup J)$ are projective through
radius $v-|J|$. They satisfy the restricted rows. This conditioning
is different from prescribing zeros on deleted columns in
Lemma~\ref{lem:delete}.
\end{remark*}

\subsection{One character calculation for two tests}
\begin{proposition}\label{prop:characters}
Suppose each coordinate is a prime field considered as an additive
group. On disjoint components, possibly of different primes, take
projective affine tables of common radius $v$ and their products.
Assume each table satisfies every constraint whose scope it contains.
If $3r\le v$, the products satisfy both local test conditions of
Section~\ref{sec:transfer} for any list of fields whose
characteristics avoid the coordinate primes.
\end{proposition}
\begin{proof}
Local validity passes to the products since the systems are
disjoint. We construct the maps and verify the two tests.

Extend the coefficient field to contain primitive roots of unity
of the coordinate orders. We use the complex numbers for the real
test. Each character $\chi_\alpha$ is the product of powers of
these roots, one per coordinate, indexed by a vector $\alpha$ in
the product group. Character orthogonality holds since the orders
are invertible. The characters with $|\supp\alpha|\le j$ form
a basis of $R_{K,j}$ over the extended field.

Identify two indices of support size at most $r$ if their
characters have constant ratio on the table of the union of
their supports. Write this ratio as $\omega(\alpha,\beta)$,
with the first character in the numerator. A table on the union
of three supports exists, and projects onto every pair table.
Hence this is an equivalence relation with
\[
 \omega(\alpha,\beta)\omega(\beta,\delta)=\omega(\alpha,\delta)
\]
within each class. Fix a representative $\alpha_0$ in each class
and send $\chi_\alpha$ to $\omega(\alpha,\alpha_0)$ times the
class basis vector. Denote the map by $\Phi_K$, restricting scalars
back to $K$ for the field test.

On any one table, restriction of a character is a scalar times
a character of the direction group. Two such direction characters
are equal exactly in the case of a constant ratio on the smaller
union table, by projectivity. Different direction characters are
linearly independent. This proves \eqref{eq:test}. The class
description itself can use different roots in different fields.
The zero test always concerns the same tuples.

On $R_{K,j}$ choose a reference among the indices of support at
most $j$ in each represented class. The kernel over the extension
is spanned by differences
$\chi_\alpha-\omega(\alpha,\beta)\chi_\beta$ of that level.
Multiplying by a one-coordinate character translates both indices.
Their ratio is unchanged on the old union enlarged by that
coordinate, hence also on the new union, even if supports shrink.
This proves the multiplication rule by linearity.

Over $\CC$ define $\E$ on the character basis up to level $2r$
by averaging each character on its support table. Uniform measures
project to uniform measures, since projection fibers of a coset
all have equal size. Thus $\E$ gives the stated averages on local
functions. The average of $\chi_\alpha\overline{\chi_\beta}$
is zero for different classes and $\omega(\alpha,\beta)$ within
a class. With orthonormal class vectors we have
\begin{equation}\label{eq:gram}
             \E(|f|^2)=\|\Phi_{\CC}(f)\|^2
                 \qquad(f\in R_{\CC,r}).
\end{equation}
Conjugate characters have conjugate averages, so the restriction
of $\E$ to real functions is real and is nonnegative on squares.
No assertion about the sign of a finite-field quantity is needed.
\end{proof}

For example, over binary coordinates a relation $x_i+x_j=1$
on a pair table identifies the characters $(-1)^{x_i}$ and
$(-1)^{x_j}$ with ratio $-1$. Their sum has zero squared norm.
Formula~\eqref{eq:gram} performs the same comparison for a sum
whose full set of coordinates need not fit in a table.

\section{A field-independent test for partial matchings}\label{sec:matching}

Give each left vertex of $H_n$ one choice among its neighbors.
The $2n$ left vertices are pigeons and the $n$ right vertices are
holes. Forbid pairs choosing the same hole. The direct encoding
is the graph functional pigeonhole principle. We use the following
external degree bound \cite[Theorem~5.8]{MN}. If left degree is
at most eight and every nonempty left set of size at most $s$
has at least as many unique neighbors as vertices, the degree of
a polynomial calculus refutation over any field is greater than
$s/16$. The same bound holds for PCR, since substituting $1-x$
for $\bar x$ converts a twin multiplication to subtraction after
one multiplication without increasing degree. The size of this
conversion is irrelevant here. Multilinearizing the resulting lines
as in \cite[Section~2.2]{MN} can only reduce degree.

\subsection{How much of a matching can be prescribed?}
We use the extendible matchings of Atserias, M\"uller and
Oliva~\cite{AMO}. A tuple of choices on $T$ is \emph{extendible} if it is injective
and any set of at most $R$ further pigeons can be matched respecting
it. The empty tuple qualifies by Hall's theorem and
\eqref{eq:boundary}. The definition allows a different matching
for each request. Parts (i) and (ii) below give their Hall
argument with our parameters. Part (iii) connects this property to
the degree bound after fixing a partial matching.

\begin{lemma}\label{lem:matching}
Let an injective tuple on $T$ use holes $Y$.
\begin{enumerate}
\item If it is not extendible, some set $U$ of fewer than $|T|$
further pigeons has $|N(U)\setminus Y|<|U|$.
\item If it is extendible and $1+8(|T|+1)\le R$, any one further
pigeon can be given a value keeping the tuple extendible.
\item If it is extendible and $|T|\le R/2$, the direct formula
with this tuple fixed has PCR degree greater than
$\lfloor R/2\rfloor/16$ over every field.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), apply Hall's theorem to a failed request. The resulting
set $U$ has size at most $R$, so $|N(U)|\ge2|U|$ forces
$|U|<|Y|$. For (ii), suppose a requested pigeon $i$ has no good
choice. For every unused choice take a failure witness from (i)
for the enlarged tuple. Their union together with $i$ has size
at most $1+8(|T|+1)$. A matching of that request must give $i$
an unused choice, contradicting the corresponding witness.

For (iii), deleting the occupied holes can damage expansion.
We apply the boundary closure argument of Berkholz and
Nordstr\"om~\cite[Lemma~4.4]{BN} to the graph with $T$ removed
on the left. Its remaining left sets retain their original boundaries.
Start with $L=\varnothing$. Among pigeons outside $T\cup L$ and
holes outside $Y\cup N(L)$, whenever a nonempty set of at most
$\lfloor R/2\rfloor$ pigeons has fewer unique neighbors than its
size, add it to $L$ as a batch. We claim $|L|\le|Y|$ throughout.
Indeed, by the previous bound the enlarged $L$ has size at most
$R$. Each of its unique neighbors in the original graph either
belongs to $Y$ or was a unique neighbor of its batch when added.
It cannot have met an earlier batch in the latter case. Thus
\[
                  2|L|\le|\partial L|\le |Y|+|L|.
\]
At termination match $L$ respecting the pin on $T$. Fix these
additional choices and forbid the occupied holes to all remaining
pigeons by setting their corresponding bits to zero. The residual
graph restores precisely the holes in $N(L)\setminus Y$ not used
by this matching, with all their incidences to remaining pigeons.
Restoring whole holes cannot decrease any left boundary. There are still $n$ more
pigeons than holes, and the remaining clauses give exactly its
direct formula, up to repetitions. The cited degree bound applies.
Restrictions do not increase PCR degree.
\end{proof}

\subsection{A space of consequences in each field}
Fix an extendible pin on $T$, $|T|\le b$, and assume
$1\le b\le\lfloor R/2000\rfloor$, with $b$ sufficiently large.
Keep each remaining pigeon on its original domain. Forbid the
occupied choices by unary constraints. This is the pinned direct
formula used below. The extra deletions in Lemma~\ref{lem:matching}(iii)
were only for the degree estimate. On any $U$ of at most $r=4b$
remaining pigeons let $\AC(U)$ consist of tuples which together
with $T$ are extendible. Restrictions of extendible tuples remain extendible. For a new
request, remove previously matched pigeons from it, match the
others respecting the old tuple, and restore the removed choices.
For the converse direction apply Lemma~\ref{lem:matching}(ii)
one pigeon at a time. This proves projectivity and nonemptiness. All
scoped constraints hold on these tables.

\begin{proposition}\label{prop:matchtest}
The field part of the local test holds on these tables over
every field.
\end{proposition}
\begin{proof}
Choose a reference value per pigeon. Write $\widehat f$ for the
canonical polynomial of a function in the tensor basis of
Section~\ref{sec:transfer}, using positive one-hot variables for
the nonreference indicators. In $R_{K,r}$ let $W_K$ be the
subspace of functions whose canonical polynomials are derivable
as zero in degree at most $20b$ from the pinned direct formula.
Take the quotient map by $W_K$. By Lemma~\ref{lem:matching}(iii),
$1\notin W_K$ since $20b<\lfloor R/2\rfloor/16$.

We spell out normalization because the degree here is a formal
degree. On each pigeon, the equation that the choices sum to
one follows at constant degree from the one-hot clauses. One can
expand in all assignments to the at most eight bits modulo Boolean
and complement equations. Each illegal assignment mask is a
multiple of a violated premise. More generally, any polynomial
of bounded degree in a bounded number of bits vanishing on a
fixed local relation has such an ideal representation with
bounded degree and size. This follows by replacing twins with
complements, reducing powers and expanding the resulting multilinear
polynomial in assignment indicators. Each monomial multiple can
be formed by successive symbol multiplications. We use this fact
also over $\R$.

To multiply $\widehat f$ by a value indicator, multiply just the
last line of its derivation. Use idempotence and pair exclusions
on the affected coordinate, and replace a reference indicator by
one minus the others. Each correction multiplies a constant-degree
identity by a monomial on at most $r$ other coordinates. Consequently
normalization costs degree at most $r+O(1)$ apart from the existing
derivation. The same reasoning works for a function on $U$ with
$|U|=r$ when the factor is on $U$, since the result is still on
$U$. This proves kernel stability in the required range.

For a tuple $a$ on $U$ let $e_a$ be its indicator. If the enlarged
tuple on $T\cup U$ collides, its exclusion follows from a unary
or pair axiom. If it is injective but fails extendibility,
Lemma~\ref{lem:matching}(i) supplies a witness $V$ of size
less than $|T|+|U|$. Each extension to $V$ violates a collision
or an occupied-hole exclusion. Derive all their masks and sum
over one pigeon at a time using the one-hot sums. This derives
$e_a=0$ in degree at most $|U|+|V|+O(1)\le9b+O(1)$.
Eliminate reference indicators successively to get the canonical
form within the same budget. No size bound on this calculation
is needed. Every function on $U$ vanishing on $\AC(U)$ is a
linear combination of these excluded indicators.

Conversely, if $f\in W_K$ is on $U$ and $f(a)\ne0$ at an
extendible tuple, multiply by the factors of $e_a$ and normalize
on $U$ as above. Dividing by $f(a)$ gives $\widehat e_a=0$.
Pinning the tuple gives a refutation of degree at most $20b$,
contradicting Lemma~\ref{lem:matching}(iii) since $|T|+|U|\le5b$.
This proves \eqref{eq:test}.
\end{proof}

\begin{corollary}[Residual systems]\label{cor:residual}
Consider a fixed positive number of disjoint systems of the
following kinds, each with size parameter $n$ or $2n$. All
coordinate primes and the method list are fixed independently of $n$.
\begin{enumerate}
\item Sparse affine systems of Lemma~\ref{lem:delete}, or
unmodified sparse systems conditioned on a table tuple, with
remaining projective radius $\Omega(n)$.
\item Matching systems with an extendible pin on at most
$\lfloor R/2000\rfloor$ pigeons.
\end{enumerate}
Encode every remaining coordinate by two shares. If the available
fields avoid all the affine primes, every flat or hybrid proof
costs $2^{\Omega(n)}$, provided that $\SOS$ is absent whenever
a matching system remains.
\end{corollary}
\begin{proof}
First choose $b_i$ separately on each component. Take
$\lfloor R_i/2000\rfloor$ for a matching component with expansion
radius $R_i$ and $\lfloor v_i/12\rfloor$ for an affine component
of remaining radius $v_i$. Build each test at its own level, then
restrict its map and tables to $b=\min_i b_i=\Omega(n)$.
This permits a matching pin larger than the final common level
would have allowed in its construction.
Lemma~\ref{lem:delete} and the fiber construction following it
ensure local validity of the affine tables, including every row
shortened by fixing columns. Apply Propositions~\ref{prop:characters}
and~\ref{prop:matchtest}. Use Lemma~\ref{lem:tensor} when the
real method is absent. With the real method, all components
are affine and Proposition~\ref{prop:characters} works on their
product. Simulate resolution in a spare characteristic avoiding
all affine primes. Lemma~\ref{lem:transfer} gives the conclusion.
\end{proof}

\section{A block for each required set of methods}\label{sec:blocks}
Fix $\varnothing\ne B\subseteq\MC$. We construct a formula $U_B$
that requires every member of $B$. One member, the \emph{final method},
handles the main constraints after the others certify activation clauses. If $\star\in B$ choose $\star$
as the final method. Otherwise choose any $q\in B$. Denote the
final method by $a_0$ and put $P=B\setminus\{a_0\}\subseteq\PP$.

\subsection{The main constraints and the activation bits}
There are $2n$ indices $i$. Use one of the following main systems.
\begin{itemize}[leftmargin=1.5em]
\item If $a_0=\star$, use the $2n$ pigeons and $n$ holes of
Section~\ref{sec:matching}. Their choices are sums of two shares
in $\mathbb Z/d_i\mathbb Z$, where $d_i$ is the number of
neighbors of pigeon $i$, in a fixed order. Only two \emph{active}
pigeons are forbidden to collide. Every pigeon still has both
one-hot shares.
\item If $a_0=q$ is a prime, use $M$ from $H_n$ over $\F_q$.
Pick a marked row $k$ and require
\[
                    (M X)_i=(e_k)_i
                  \quad\text{at every active row }i .
\]
Each column value $X_j$ is a difference of two shares.
\end{itemize}

For each $i$ and $p\in P$ introduce ordinary bits $u_{i,p},v_{i,p}$.
Write $w_{i,p}$ for their exclusive-or. Index $i$ is active if
$w_{i,p}=0$ for every $p\in P$. In particular, for $P=\varnothing$
the entire main system is active.

For each $p\in P$ use a separate copy $M^{(p)}$ of the matrix
of $H_{2n}$ over $\F_p$. Choose $2n$ distinct marks
$\iota_p(i)$ as in Lemma~\ref{lem:matrix} and require
\begin{equation}\label{eq:aux}
   M^{(p)}(z_p^+-z_p^-)=\sum_{i=1}^{2n}w_{i,p}\,e_{\iota_p(i)} .
\end{equation}
All columns have two one-hot shares. Write the full local
forbidden tables including the relevant activation bits.
For each forbidden tuple use the negative indicator of each specified
share value and one literal per specified activation bit, positive
for value zero and negative for value one. Fixing whole shares to
legal values and fixing activation bits thus leaves exactly the
forbidden table of the restricted relation, up to repetitions. No new
variables represent the $w_{i,p}$, decoded symbols or activation
predicates. All coordinates, relations and clauses have bounded
local sizes for fixed $B$. Each pigeon meets at most $8\cdot15$
other pigeons and each column meets at most sixteen rows.
Consequently the formula has bounded occurrence and length
$\Theta(n)$.

\begin{example}[One activation]\label{ex:activation}
For $B=\{p,\star\}$ the two possible opt-outs of pigeon $i$ are
$(u_{i,p},v_{i,p})=(1,0)$ and $(0,1)$. Excluding them gives
\[
       \neg u_{i,p}\lor v_{i,p},\qquad
       u_{i,p}\lor\neg v_{i,p}.
\]
An answer to either bit alone is compatible with activation
regardless of the chosen hole. A modular prover can exclude both
opt-outs without determining the common bit.
\end{example}

\subsection{One batch and the final calculation}
\begin{proposition}\label{prop:upper}
The formula $U_B$ is inconsistent. When all of $B$ is available
one simultaneous batch of $4n|P|$ binary clauses followed by a
single certificate has polynomial cost. For a singleton $B$
a native refutation suffices.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:extract} applied to \eqref{eq:aux} forces all
$w_{i,p}$ to vanish. The fully active main system is inconsistent
by the pigeonhole count or the choice of $e_k$.

In the field of a row, represent a share by the sum of its values
times their one-hot indicators. The truth polynomial of exclusive-or
is $u+v-2uv$, also in characteristic two. The local expansion in
Proposition~\ref{prop:matchtest} derives each row equation from its
bounded table. Taking linear combinations with the functionals
in \eqref{eq:extract} derives the vanishing of each exclusive-or.
Under the units falsifying either clause of
Example~\ref{ex:activation} it equals one. Each certificate can
be written independently from the input, repeating the row
calculation if necessary. There are only linearly many certificates
of polynomial cost.

For a modular final method the certified equalities and the
local tables yield all the unguarded row equations by the same
bounded calculation. The functional for $k$ gives $1=0$.
For a real final method let $X_{ij}$ be the sum over pairs of
share values decoding to hole $j$ of the products of their
two indicators. Put $c_j=\sum_{i\sim j}X_{ij}$. Modulo the
equations of the input and the certified clauses we have
\[
 \sum_{j\sim i}X_{ij}=1,\qquad X_{ij}^2=X_{ij},\qquad
 X_{ij}X_{i'j}=0\quad(i\ne i').
\]
Each identity has a bounded local ideal representation, since
it uses at most two pigeons and their activation bits. Thus
\begin{equation}\label{eq:count}
   \sum_{j=1}^n(1-c_j)^2
        \equiv n-\sum_j c_j\equiv n-2n=-n .
\end{equation}
Indeed $c_j^2-c_j$ is a sum of the displayed idempotence errors
and twice the collision products. Subtract the corresponding
ideal corrections and divide by $n$. Using $n$ copies of each
square $((1-c_j)/n)^2$ gives the required coefficient $1/n$
with rational data. This is \eqref{eq:sos} using equations only.
\end{proof}

\subsection{How to leave just one obstruction}
Call a main system with everything active and no auxiliary systems
a \emph{basic instance} of method $a_0$. A restriction leaving a
basic instance of a specified method will be used to test a
proof that lacks this method.

\begin{lemma}\label{lem:leave}
For any $a\in B$, $U_B$ restricts to a two-share instance of the
type in Corollary~\ref{cor:residual} corresponding to $a$.
For $a=\star$ this is a matching system. For a prime it is an
inconsistent affine system in that characteristic.
\end{lemma}
\begin{proof}
To retain $a_0$ set every activation pair and every auxiliary
column difference to zero, using legal fixed shares. To retain
$p\in P$ instead, make every $w_{i,p}=1$ and all other activation
pairs equal. Fix arbitrary legal main shares and equal auxiliary
shares for every other prime. All main constraints are disabled.
The remaining system \eqref{eq:aux} in characteristic $p$ has ones
at all marks. It is inconsistent by \eqref{eq:extract} and has
the local tables of Lemma~\ref{lem:delete} with $J=\varnothing$.
Both shares of every retained coordinate stay free. These are
ordinary bit restrictions because the clauses exhaust the
forbidden tuples on their scopes.
\end{proof}

\section{Why queries cannot replace exchange}\label{sec:case}
For the two-method block the adversary faces two different
requirements after a short path.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Proposed leaf & Complete the path by & Obstruction left\\
\midrule
$\PCR$ or resolution & Activating all pigeons & Matching\\
Real $\SOS$ & Disabling all but a small matched set & Modular equations\\
\bottomrule
\end{tabular}
\end{center}
The two completions need only agree on the answers already given.
We keep both options available until sufficiently many queries
have been made. The same strategy works across several blocks.

\begin{proposition}\label{prop:cases}
Take a fixed nonempty collection of disjoint blocks $U_B$ with
a common $n$. Fix an available set $A$. Suppose every block has
at least two methods or is a singleton whose method is absent
from $A$. Every pure case refutation costs $2^{\Omega(n)}$.
The conclusion still holds if a leaf may use a flat transcript
over resolution and at most one fixed member of $A$, chosen
separately at that leaf.
\end{proposition}
\begin{proof}
Take $R=\lfloor\gamma n\rfloor$ and $t=\lfloor R/10000\rfloor$.
We describe a path on which the first $t$ newly touched objects
can each answer either value for the bit queried first. All
private choices for an object are fixed at its first touch and
retained in every completion below.
We count across the whole collection.

\hl{Answering queries}
In a modular main system use the unconditioned affine tables of
Lemma~\ref{lem:delete} for $MX=e_k$. On first touching a column,
extend the chosen tuple of column differences by projectivity.
Choose a lift to two shares giving the requested answer. Each
activation pair in a modular block is a separate object. Fix it
to an equal pair at its first touch.

In a matching main system a pigeon is one object, including both
choice shares and all its activation pairs. Maintain an extendible
matching on the touched pigeons by Lemma~\ref{lem:matching}(ii).
Lift its new value to the two shares and make every activation
pair equal. Finally, each auxiliary column in every block is an
object. Fix its two shares to equal values when first touched.

To justify the freedom in these instructions, either share in
a prescribed sum or difference can take every value. Its alphabet
has at least two values, so the first queried indicator can be
either zero or one. An equal activation pair has the same freedom.
Later queries to a touched object use its fixed private values.
The estimates $1+8(t+1)\le R$ and $t<\lfloor R/32\rfloor$ hold
for all sufficiently large $n$.

\hl{An early leaf}
Suppose a leaf is reached with fewer than $t$ objects touched.
For a leaf using method $h\in A$ choose in each block an
$a\in B$ different from $h$, possible by the hypothesis.
For a resolution-only leaf choose any $a\in B$. We show that
further fixing bits consistently with the path leaves just the
obstruction of type $a$ in each block.

If $a=a_0$, activate every index and equalize all auxiliary
shares within each pair. For a modular main system the touched
column differences form a tuple in its table. Condition on it.
The remaining radius is at least $\lfloor R/32\rfloor-t$.
For a matching main system the touched pigeons form an extendible
pin of size at most $t$. Previously occupied choices are forbidden
on the remaining share pairs. Leave both shares of every untouched
main coordinate free in either case.

If $a=p\in P$, let $J$ be the touched columns of this auxiliary
matrix. Their differences are zero and $|J|\le t\le
\lfloor\gamma(2n)\rfloor/16$, so Lemma~\ref{lem:delete} applies. Let $I$ consist of all
indices whose activation bits have been touched, including
all touched pigeons for a matching system, together with
\[
                    \{i:\iota_p(i)\in D(J)\}.
\]
Lemma~\ref{lem:delete} gives $|I|\le2t$. Keep exactly these
indices active, making $w_{i,p}=1$ outside $I$ and all other
exclusive-ors zero. To satisfy the active constraints in a
modular main system, extend the private tuple to all columns
meeting rows in $I$. This needs at most $t+8|I|\le17t\le\lfloor R/32\rfloor$
columns, within the original table radius. The active rows hold on this
extension. Lift the new values and fill the remaining columns arbitrarily.
In a matching system, the at most $2t$ additional requests can
be matched by extendibility. Choose lifts and fill in the inactive
pigeons arbitrarily.

Set all other auxiliary differences to zero. Leave both shares
free in the untouched columns of the $p$ system. Its remaining
right side is zero on $D(J)$ and nonzero on some mark since
$|I|<2n$. It is outside $\im M^{(p)}$ by \eqref{eq:extract},
hence outside the smaller image after deletion. Its projective
tables are supplied by Lemma~\ref{lem:delete}.

The completions use disjoint variables in different blocks.
If the leaf uses $\star$, all residual systems are affine.
For a modular leaf all residual affine primes differ from its
characteristic, and matching systems are permitted. A resolution
leaf can use a spare field. Thus Corollary~\ref{cor:residual}
and restriction give exponential cost already at this leaf.
The completion is chosen after seeing the proposed leaf method.

\hl{Counting nodes}
At a first touch take the answer leading to the child with fewer
nodes, breaking ties arbitrarily. At other queries follow the
private assignment. Either the resulting leaf is early or the
number of nodes has decreased by a factor of at least two at
least $t$ times. In the latter case the original tree had at
least $2^t$ nodes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Use $U_{\{p,\star\}}$. Proposition~\ref{prop:upper} gives the
$4n$ independent exports. Lemma~\ref{lem:leave} and
Corollary~\ref{cor:residual} apply when a method is absent.
Proposition~\ref{prop:cases} bounds even $\lawc_{\mathrm{loc}}$
from below, so Proposition~\ref{prop:path} gives the claimed
matching across methods. The same proof allows any fixed list of additional prime
fields distinct from $p$.
\end{proof}

\section{Prescribing which sets of methods succeed}\label{sec:assembly}

Every $U_B$ with $|B|\ge2$ requires communication at polynomial
cost, by Propositions~\ref{prop:cases} and~\ref{prop:path}. To prescribe a separate case law
we also need a different block on which a few queries suffice.

\begin{lemma}[A bounded-occurrence selector]\label{lem:selector}
For nonempty $T\subseteq\MC$ there is a bounded-width,
bounded-occurrence CNF $V_T$ of linear length with the following
properties. With $T$ available it has a polynomial-cost case proof
of constant query depth and a polynomial-cost one-batch proof.
For every $a\in T$ a restriction leaves $U_{\{a\}}$. If $T$ is a
singleton it has a native proof in that method.
\end{lemma}
\begin{proof}
For a singleton use $U_T$ itself. Otherwise make disjoint copies
of the singleton blocks, with selector bits $s_a$ constrained to
have exactly one true value. For each $a$ make a chain of fresh
copies $s_{a,j}$ starting at $s_{a,0}=s_a$, with consecutive
equalities encoded by both binary implications. Guard the $j$th
clause $C_j$ of the corresponding block by $\neg s_{a,j}$. The
copies keep the number of occurrences bounded. Selecting $a$,
fixing all chains accordingly and fixing inactive block variables
leaves precisely the desired block.

Under $s_a=1$ the two implications per link give the difference
of consecutive bits as an equation, using complementation.
Summing gives $s_{a,j}-1=0$. The guarded equation is
$s_{a,j}P_{C_j}=0$. Subtract $P_{C_j}(s_{a,j}-1)$ to recover
the unguarded equation. These are polynomial-cost PCR deductions
in any field. Over the reals they are explicit ideal representations.
Substitute them into the equation-only certificate of
Proposition~\ref{prop:upper}, expanding the equation multipliers.
There is only one level of substitution, with polynomial overhead.

Querying the selectors now suffices. Illegal selector values
violate an input clause. On a legal assignment the selected
method finishes. Alternatively certify all units $\neg s_a$
simultaneously in the corresponding methods and resolve against
the at-least-one clause.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Write $\Min(f)$ and $\Min(g)$ for the minimal true sets. On
pairwise disjoint bits take
\begin{equation}\label{eq:formula}
 F_n=\bigwedge_{\substack{B\in\Min(f)\\ g(B)=0}} U_B
          \ \wedge\ \bigwedge_{T\in\Min(g)} V_T .
\end{equation}
Every $U_B$ in this display has $|B|\ge2$ by $i_f\le g$.
There is at least one block because $f(\MC)=1$.
The number of blocks is fixed, so the length, width and
occurrence claims follow.

\hl{Upper bounds}
If $g(A)=1$, a selector with $T\subseteq A$ supplies both case
and exchange proofs. If $f(A)=1$ but $g(A)=0$, a minimal true
$f$-set in $A$ supplies $U_B$ and Proposition~\ref{prop:upper}
applies. If $i_f(A)=1$, a singleton in $\Min(g)$ supplies a
native proof. In each case the other conjuncts can be ignored.

\hl{Exchange lower bound}
If $f(A)=0$, each block lacks a required method, since $g\le f$.
For each selector choose a missing member and restrict to its
singleton. In each remaining block use Lemma~\ref{lem:leave} for
a missing member. When $\star\in A$ all resulting systems are
affine. Otherwise the collection may include matching systems.
All affine primes are absent from $A$. Corollary~\ref{cor:residual}
on the entire conjunction gives exponential cost even for hybrids.
It would not suffice to bound the components separately.

\hl{Native and case lower bounds}
If $i_f(A)=0$, apply the exchange lower bound to every singleton
in $A$ and to $\varnothing$ for resolution. If $g(A)=0$, restrict
each selector to a singleton missing from $A$. The untouched
$U_B$ all have at least two methods. Proposition~\ref{prop:cases}
gives the exponential bound for both case conventions, since
Lemma~\ref{lem:simulation} also preserves local reuse. Applying
Proposition~\ref{prop:path} to the original formula with this bound
on $\lawc_{\mathrm{loc}}$ gives the matching for every labeling. All constants can be made uniform over
$A$ because the method list is fixed. The one-batch proofs give
the matching upper orders on communication.
\end{proof}

\begin{corollary}[Local reuse at leaves]\label{cor:reuse}
Allow a case leaf to use an arbitrary flat proof with resolution
and at most one chosen additional method. Among families on which
resolution alone is not polynomial and the full list succeeds
with exchange, the possible exchange and case laws for this
convention are exactly the monotone pairs in \eqref{eq:laws}.
\end{corollary}
\begin{proof}
The lower bound in Proposition~\ref{prop:cases} already allows
this reuse. To check the empty set, a flat resolution-only proof
can be combined into a single resolution proof at polynomial cost.
Restrict each local refutation by the units falsifying its target
$C$, and append $C$ to every surviving line. Each surviving input
or message premise with $C$ appended is a weakening of the original.
The pivots are free under the restriction, so the lifted inferences
derive $C$. Append these deductions in order, reusing the clauses
already proved. Thus $f(\varnothing)=0$ under the hypothesis.

Both laws are monotone, and a successful
singleton exchange proof is an allowed one-leaf proof. A case
tree of such leaves is a hybrid. Flatten it by
Lemma~\ref{lem:simulation}, obtaining $g\le f$.
\end{proof}

\paragraph{Scope.}
For a leaf restricted to a single certificate we assert the
realization in Theorem~\ref{thm:joint}. The necessity argument
in Corollary~\ref{cor:reuse} uses local reuse. In particular it
does not compress a sequence of real identities to a single static
identity. Products of inequality premises, new proof variables,
and messages represented by circuits are outside the model. The
communication lower bound counts distinct clauses cited across
methods and the input bits they contain on one path. Resolution
may mediate the exchange. The bound imposes neither a direction
of transfer nor a requirement of several rounds. One simultaneous
batch attains the optimal linear order when $g(A)=0<f(A)$.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{3pt}

\endgroup
\end{document}